\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Perfect One-Bit Secret Sharing with Exponent 0.362571},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\cW}{\mathcal W}

\title{\bfseries\fontsize{17}{20}\selectfont Perfect One-Bit Secret Sharing\\[2pt] with Exponent 0.362571}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How many bits must a dealer distribute to share one bit perfectly
for an arbitrary monotone access structure on $n$ players?
We give a uniform upper bound of $(9/7)^n 2^{o(n)}$ on the sum
of the fixed binary share lengths. The leading base-two exponent
is at most $\log_2(9/7)<0.362571$. Nir obtained $0.494$ in the
same model. The dealer's computation and the public description
are unrestricted.

Split the players into two sets. We use a family of binary
syndromes with the following property. For every forbidden coalition
one syndrome recovers the same missing set on every visible row.
Consequently one random bit can mask all the entries the coalition
sees. This lets us combine the masks for all syndromes into one
function per column. Random decompositions into tables on a few
blocks preserve privacy when the coalition sees only a restriction
of each function.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a search with OpenAI's Codex for improvements
in secret sharing. He selected the single-bit problem, asked for
comparisons under the same cost measure and requested a further
review of constructions that had fallen short of the subexponential
target. That review led to the present revision.

OpenAI's GPT-6.3 Astra developed the conditional sampling method
and the construction using syndromes. Separate model runs examined
the privacy and cost arguments. Codex wrote the paper, simplified
the covering proof and checked the numerical certificate by exact
arithmetic. Codex formalized the improved theorem in Lean using
fixed blocks, including the construction of individual binary
shares and the passage from finite covers to the asymptotic rate.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

A dealer distributes shares of a secret bit among $n$ players. Every
authorized set must recover the bit. The joint distribution of all
shares held by any other set must be identical for the two values
of the bit. How large can the smallest total share length be, in
the worst case over the choice of authorized sets?

For linear schemes over a fixed finite field the answer in the
leading exponent is $1/2$. Nir \cite{Nir} obtained a matching
upper bound and combined a linear construction for restricted
access structures with nonlinear schemes to give exponent $0.494$
for unrestricted sharing of one bit. We improve the latter bound.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ there is $n_0$ such that for all $n\ge n_0$
and every monotone access structure on $n$ players rejecting the
empty set, there is a perfect secret-sharing scheme for one bit
with fixed binary share lengths $w_1,\ldots,w_n$ satisfying
\[
                     \sum_{i=1}^n w_i\le 2^{(\log_2(9/7)+\varepsilon)n}.
\]
The dealer uses a finite random seed independent of the secret.
All decoders are deterministic.
\end{theorem}

The first version of this work~\cite{V1} obtained $0.464$ by a
recursive construction. Here we use just its conditional sampling
argument. The new construction reduces the leading exponent by
more than $0.101$.
The bound concerns a single bit without amortization. It is still
exponential. We place no restriction on computation, the description
of the access structure or the size of public tables. The parties
receive no correlated setup. There is no restriction to linear
maps or to a fixed number of uniform random bits.

\pa{Idea of the proof}
Fix a size $k$ of minimal authorized sets. A split into left and
right players represents a set by a row $X$ and a column $V$.
The direct scheme shares the secret independently on every
positive pair. We want to pay separately for a family of row
measurements and a family of column functions.

A measurement indexed by a set $T$ hides a bit indexed by $T$
and determines a specified subset of the other bits. Section~2
constructs this law using two characteristics. The row selects a
set $T_j(X)$ for each syndrome $j$. It always misses $X$, which
lets the dealer suppress unrecoverable terms at a positive pair.
For a forbidden coalition $F$, one syndrome selects exactly the
left players missing from $F$ at \emph{every} visible row.
The corresponding hidden bit occurs once in every visible entry
of the masked secret. All other terms can be disclosed in the
privacy proof. It is essential that the hidden bit be the same
throughout this view.

To exploit this property one must also control the partial
information in the shares. We split the left side into small pieces.
The row domain factors as a product, and every scalar delivered
function is a sum of terms involving few pieces. Section~3 shows
how to share the tables of these terms so that even their joint
view discloses only the visible restriction of the sum. Section~4
assembles the scheme. Section~5 chooses the split by balancing
the costs after covering an entire layer.

\pa{Prior work}
Constructions for general and uniform access structures
\cite{ABFNP} and the upslice and downslice approach of Applebaum
and Nir \cite{AN} use the possibility of concentrating difficult
behavior on a weight layer. The latter give complexity
$1.5^{n+o(n)}$. The comparison here is with the subsequent
one-bit bound in \cite[Theorem~1.5]{Nir}, using the revised
version. Sharing a long secret and dividing by its length is a
different optimization \cite{AA}. The modular tests are related
to composite-modulus set systems \cite{Grolmusz}. The new use of
the tests is to produce conditionally fair bits with measurements
of low degree. The multislice formula model of
\cite{BN} charges for a formula computing a monotone function.
Our dealer may use an arbitrary public table of distributions.
In particular there is no claim of a formula of the same size.

\section{Conditionally fair bits}\label{sec:selector}
All logarithms have base two unless written $\ln$. A scheme uses
a finite seed with a fixed law independent of the secret. A player's
share is a deterministic function of the secret and the seed. The
cost is the sum of the players' fixed binary lengths. Decoding is
exact on every seed in the support. All public choices below are
fixed before the dealer receives the secret.

We specialize the conditional distribution of \cite{V1} to a
single uniform bit. Write $l=2m$, $\cW=\binom{[l]}m$,
$N=|\cW|$. We will encode a subset of an $m$-element set by
its membership indicators followed by their complements. This
identifies all subsets with a subfamily of $\cW$.

\subsection{Two intersection tests}

For $p=2,3$ use the least power $P_p=p^j$ at least
$1+\ceil{\sqrt l}$ and put $r_p=P_p-1$.
Use one coordinate for each $T\subseteq[l]$ with $|T|\le r_p$.
Over characteristic $p$ take vectors
\[
       V_c(T)=\one_{T\subseteq c},\qquad
       U_d(T)=\one_{T\cap d=\varnothing}\binom{r_p}{|T|}.
\]
Vandermonde's identity gives
\[
        U_d^{\mathsf T} V_c
          =\sum_j\binom{|c\setminus d|}{j}\binom{r_p}{j}
          =\binom{|c\setminus d|+r_p}{r_p}.
\]
This is one on the diagonal. By Lucas' congruence a nonzero value
requires $P_p$ to divide $|c\setminus d|$. Indeed the low $j$
base-$p$ digits of $r_p$ are all $p-1$ when $P_p=p^j$, so the
upper argument must end in those digits as well. The coprime powers
have product larger than $l$. On a common layer, vanishing of the
difference size implies equality.

Write $u_d,v_c$ for the two ternary vectors and $p_d,y_c$ for
the binary vectors, with dimensions $D,B$ respectively. We use
the ternary entries in an extension field. Both dimensions are
at most $(l+2)^{3(\ceil{\sqrt l}+1)}$. We have
\begin{equation}\label{eq:cross}
 u_c^{\mathsf T}v_c=p_c^{\mathsf T}y_c=1,\qquad
 c\ne d\ \Longrightarrow\
 u_d^{\mathsf T}v_c=0\quad\text{or}\quad p_d^{\mathsf T}y_c=0 .
\end{equation}

\subsection{An exact change of measure}
Let $E$ be the field of order $q=3^{l+5}$. Let $G_c$ map $E$
to bits with fiber sizes $(q\pm1)/2$. For a uniform $U\in E$ put
\[
  e_c(a)=\frac{1}{2\Pr[G_c(U)=G_c(a)]}-1 .
\]
Then $\E e_c(U)=0$ and $|e_c|\le 1/(q-1)\le 1/(8N)$.
Weighting $U$ by $1+e_c(U)$ makes $G_c(U)$ exactly fair.
Write $\nu_c$ for the fair bit law.

Put $t=D+1$. Choose pairwise distinct $\xi_c\in E$ and let
$A_c:E^t\to E$ evaluate a polynomial of degree less than $t$,
given by its coefficient vector, at $\xi_c$. For every set of at
most $t$ indices the evaluations are jointly surjective by
interpolation. Applied to a uniform vector they give independent
uniform field elements.

Draw a directed edge $c\to d$ for distinct words when
$u_d^{\mathsf T}v_c\ne0$. Every acyclic induced set has at most
$D$ vertices. Indeed, in a dependence among the $u_d$ take a
sink in the support and test against its $v_c$. Only its own
nonzero coefficient survives.

For $R\in E^{D\times t}$ put
\begin{equation}\label{eq:tilt}
 \rho(R)=\sum_{\substack{U\subseteq\cW\\ U\ \mathrm{acyclic}}}
             \prod_{d\in U} e_d(A_d R^{\mathsf T}u_d).
\end{equation}
The empty product is one. By bounding the other terms in absolute
value, $|\rho-1|\le (1+1/(8N))^N-1<1/4$. Sample $R$ with mass
proportional to $\rho(R)$, and independently choose a uniform
$\Delta\in E^t$. Define
\[
                 Z_c=R+v_c\Delta^{\mathsf T},\qquad
                 Y_c=G_c(A_cR^{\mathsf T}u_c).
\]
\begin{lemma}\label{lem:law}
For each $c\in\cW$ and every matrix $z$,
$\mathcal L(Y_c\mid Z_c=z)=\nu_c$.
\end{lemma}
\begin{proof}
Start with uniform $R,\Delta$. Conditional on $Z_c=z$, the vector
$\Delta$ is uniform and the arguments of the error factors are
\begin{equation}\label{eq:var}
             A_d z^{\mathsf T}u_d-(u_d^{\mathsf T}v_c)A_d\Delta .
\end{equation}
Multiply \eqref{eq:tilt} by any test of $Y_c$ and take this
conditional expectation. In a term containing an out-neighbor of
$c$ the corresponding argument is fresh uniform even given all
the other varying arguments and the argument for $c$. Indeed the
term and $c$ together use at most $D+1$ evaluations. Its zero
mean kills the term.

In each remaining term omitting $c$, all arguments are fixed
by $z$. Adjoining $c$ preserves acyclicity because it has no
outgoing edge into that set. Pair the two terms. The pair inserts
precisely the factor $1+e_c$ on a uniform argument, since the
diagonal scalar is one. Its expectation against the test gives
the expectation under $\nu_c$. The remaining common factor is
the conditional mean of $\rho$ as seen by taking test one.
It is strictly positive. Dividing by it proves the assertion.
\end{proof}

\pa{The resulting source}
Write $T,D'$ for subsets of the $m$-element set and suppress their
paired encodings. Put $K_{D'}=Y_{D'}$ and
$b(T,D')=p_{D'}^{\mathsf T}y_T$. Then $b(T,T)=1$ and $K_T$ is fair
conditional on $Z_T$. When $D'\ne T$ and $b(T,D')=1$,
\eqref{eq:cross} gives $Z_T^{\mathsf T}u_{D'}=R^{\mathsf T}u_{D'}$,
so $Z_T$ determines $K_{D'}$. Each coordinate of $v_T$ and $y_T$
depends on at most $O(\sqrt{m+1})$ membership bits. Thus for fixed
source randomness each measurement entry and each pairing is a
sum of functions of at most that many positions. A measurement
has $2^{O(\sqrt{m+1}\log(m+2))}$ bits, encoding each element of $E$
in $\ceil{\log q}$ bits. The assertion for $m=0$ also follows by
using one fair key and a constant measurement.

\section{Sharing a restricted sum}\label{sec:tables}
Let $\mathcal X=\prod_{i=1}^a\mathcal X_i$, where each factor
is a nonempty family of subsets of a piece of players $L_i$
of size at most $b$. The pieces are disjoint. Identify a row $X$
with the union of its components. Over a finite field suppose
\begin{equation}\label{eq:sum}
    f(X)=\sum_{I\subseteq[a],\ |I|\le d} f_I(X_I).
\end{equation}
Fix a disjoint set $V$ of additional players, possibly empty.
For a nonempty coalition $F$ let
$\mathcal Y_i=\{x\in\mathcal X_i:x\subseteq F\}$.

\begin{lemma}\label{lem:restrict}
One can deliver $f$ so that when $V\subseteq F$ and
$\mathcal Y=\prod_i\mathcal Y_i$ is nonempty, the coalition
recovers $f|_{\mathcal Y}$ and its view can be simulated from
this restriction. Otherwise its view is independent of $f$.
The number of field symbols sent is at most
\[
  2^{O(b)}\operatorname{poly}(n)
      \sum_{h=0}^{\min(a,d)}\binom ah 2^{bh}
\]
for $a,b\le n$. The conclusion holds jointly for any family
of functions delivered with fresh independent randomness given
their values.
\end{lemma}
\begin{proof}
Sample the tuple of all tables uniformly among representations
\eqref{eq:sum}. For each slot $(I,x_I)$ require $V$, the members of
each $x_i$ for $i\in I$, and for each omitted $i$ the availability
of \emph{some} member of $\mathcal X_i$. The latter test is an OR
of at most $2^b$ conjunctions. Combine the tests by AND. Share the
entry additively at AND gates, uniformly among tuples with that
sum, and copy at OR gates. Use independent coins at each occurrence.
A constant true gate sends to every player. The empty coalition
sees nothing.

At a failed AND the successful children obtain at most a proper
subset of the splitting, independent of the input. Failed children
can be simulated independently of their assigned values by
induction. At a failed OR every child fails. At a successful gate
the whole view can be generated from the input by rerunning the
sharing. This proves the assertion about formulas and the leaf
count in the display.

If $V$ is present and the product is nonempty, the successful
entries are precisely the restricted tables. Let $\Lambda$ be
table summation and $\Lambda_{\mathcal Y}$ the restricted map.
Restriction sends $\ker\Lambda$ onto $\ker\Lambda_{\mathcal Y}$.
Indeed choose a retraction $\mathcal X_i\to\mathcal Y_i$ for each
factor. Composing each table with the corresponding retractions
extends any restricted zero sum to a zero sum everywhere. An affine
translate therefore pushes forward its uniform law to the uniform
law on the restricted fiber. This proves simulation from the sum
alone. If a factor is empty, even slots omitting that factor fail.
Independent conditional sampling proves the joint claim.
\end{proof}

\section{One syndrome for the whole view}\label{sec:syndrome}
Fix a layer $k\ge1$ of minimal authorized sets. Choose $\ell,s$
with $0\le s\le\ell\le n$ and $0\le k-s\le n-\ell$.
Choose $L$ of size $\ell$. Partition it into pieces $L_i$ of
size $d_i\le b=\ceil{n^{1/3}}$, with $a=\ceil{\ell/b}$ pieces.
Run the following construction independently for every profile
$0\le p_i\le d_i$ with $\sum_i p_i=s$. All instances use the
same secret bit $S$.

\pa{Rows and columns}
For each piece choose a binary matrix $H_i$ with $d_i$ columns
and $d_i-p_i+\ceil{\log(2n)}$ rows. Let $\mathcal X_i$ consist
of $p_i$-subsets for which the complementary columns are linearly
independent. Skip the profile if any factor is empty. Columns are
the $(k-s)$-subsets $V$ of the right side $[n]\setminus L$.
Designate $(X,V)$ if $X\cup V$ is minimally authorized.

For each tuple of binary syndromes $j=(j_i)_i$, solve $H_i z=j_i$
with support outside $X_i$, taking zero if there is no solution
in that piece. A solution, when present, is unique. Let $T_j(X)$
be the union of these supports. In particular $T_j(X)$ is disjoint
from $X$. Each of its coordinates depends only on its own piece.

\begin{lemma}\label{lem:syndrome}
For any coalition $F$ put $D_*=L\setminus F$ and
$j_*=(H_i\one_{D_*\cap L_i})_i$. For every visible row $X\subseteq F$
one has $T_{j_*}(X)=D_*$.
\end{lemma}
\begin{proof}
The missing set is supported outside every such $X$ and has
the specified syndrome in each piece. Use uniqueness.
\end{proof}

\pa{Measurements and column functions}
Use an independent copy of the source of Section~\ref{sec:selector}
with $m=\ell$ for each $j$. For each $D\subseteq L$ set $a_{D,V}=1$
if no designated pair in column $V$ has left part disjoint from $D$,
and zero otherwise. By Lemma~\ref{lem:restrict} deliver
$Z_{j,T_j(X)}$ entry by entry over $E$, without a column gate.
For each $V$ deliver just one binary function gated by $V$,
\begin{equation}\label{eq:header}
 W_V(X)=S+\sum_j\sum_{D\subseteq L}
 b(T_j(X),D)a_{D,V}K_{j,D}.
\end{equation}
The sum is in $\F_2$. Each scalar function has a representation
\eqref{eq:sum} with $d=O(\sqrt n)$. Indeed the low-degree terms
in the measurement and the pairing involve that many coordinates,
each determined within one piece. The coefficients $a_{D,V}$ and
the keys are constant as functions of $X$. Summing over all $D,j$
does not increase the number of pieces per term.

\begin{proposition}
Every designated pair reconstructs. Every forbidden coalition has
the same joint view law for both secret values.
\end{proposition}
\begin{proof}
For a designated pair $(X,V)$, $a_{T_j(X),V}=0$ for every $j$.
Every surviving term in \eqref{eq:header} is recoverable from
its measurement by \eqref{eq:cross}. Removing them leaves $S$.

For a nonempty forbidden $F$ apply the joint simulation of
Lemma~\ref{lem:restrict}. An empty visible product discloses nothing.
Otherwise disclose even the underlying sources other than $j_*$.
By Lemma~\ref{lem:syndrome}, the visible measurements of this
last source are repetitions of $Z_{j_*,D_*}$. Every accessible
column has $a_{D_*,V}=1$, since a counterexample would be a
designated positive inside $F$. All off-diagonal contributions
of $j_*$ with nonzero pairing are determined by that matrix.
After subtracting known terms, every visible entry is the
\emph{same} $S+K_{j_*,D_*}$. Lemma~\ref{lem:law} gives conditional
uniformity of this bit. This proves joint privacy, including
overlapping columns. Independent coins across instances give
privacy of the combined view.
\end{proof}

\pa{Cost and covering}
There are at most $(b+1)^a$ profiles. The syndrome count per
profile is $2^{\ell-s+a\ceil{\log(2n)}}$. Applying the two
size bounds above gives a cost per split, including all profiles, of
\begin{equation}\label{eq:draw}
 2^{O(n^{5/6}+n^{2/3}\log(n+1))}
       \left(2^{\ell-s}+\binom{n-\ell}{k-s}\right).
\end{equation}
The syndrome count multiplies only the measurement term.
Uniform selection of decompositions and the source law use finite
randomness. A seed independent of $S$ suffices, by adding uniform
kernel elements to fixed sections of the table maps.

Choose $L$ uniformly and the matrices independently with uniform
binary entries. A fixed positive has the required split with
probability
\[
 \pi=\binom{\ell}{s}\binom{n-\ell}{k-s}/\binom nk .
\]
In the corresponding profile the probability that a piece fails
its rank test is at most $1/(2n)$, by summing over nonzero binary
kernel vectors. Hence the positive is covered with probability at
least $\pi/2$. With $\ceil{2(n+1)\ln(2)/\pi}$ draws the expected
number left uncovered is less than one. Fix a covering choice
publicly. Every authorized coalition contains a minimal one. If
there are none, send nothing.

\section{Choosing the split}\label{sec:price}
We finish the proof of Theorem~\ref{thm:main}. Write $H$ for
binary entropy, continuously extended to the endpoints.
Put $x=k/n$, $\lambda=\ell/n$, $v=s/\ell$, $u=(k-s)/(n-\ell)$,
omitting zero-weight terms. Thus $x=\lambda v+(1-\lambda)u$.
Using $2^{dH(j/d)}/(d+1)\le\binom dj\le 2^{dH(j/d)}$,
the two exponents in \eqref{eq:draw} after paying for the cover are,
up to the displayed subexponential factor,
\[
 E_L=H(x)-\lambda H(v)-(1-\lambda)H(u)+\lambda(1-v),
 \qquad E_R=H(x)-\lambda H(v).
\]
We first allow real split counts. Put $a=\lambda v$,
$b=\lambda(1-v)$. They range over $[0,x]\times[0,1-x]$.
Both charges are continuous convex functions of $(a,b)$.
Indeed $(a+b)H(a/(a+b))$ is concave by weighted Jensen, and the
right side is the same expression on $x-a,1-x-b$.

\begin{lemma}
For every $x$ there is a split with
$\max(E_L,E_R)\le\log(9/7)$.
\end{lemma}
\begin{proof}
The upward closure of the achievable pairs is closed and convex,
by compactness and the two convexity assertions. Separating a
point below the optimum on the diagonal gives nonnegative
coefficients, which we normalize to $(c,1-c)$. Thus it suffices
to bound the minimum weighted cost for each $c\in[0,1]$.
The endpoint prices have minimum zero by taking all players
on one side.

For $0<c<1$ the weighted minimum equals $H(x)$ minus the least
concave majorant at $x$ of
\[
 H(v)-c(1-v),\qquad cH(u).
\]
Indeed mixtures with mean $x$ may be collapsed to one point
on each graph by concavity. The majorant is the infimum of affine
majorants, allowing limiting slopes at the endpoints. At slope
$-\log z$, $z>0$, the smallest common intercept is $\log B_c(z)$,
where
\[
 B_c(z)=\max\{z+2^{-c},(1+z^{1/c})^c\}.
\]
This follows from $\max_w(H(w)+w\log z)=\log(1+z)$, obtained
by differentiation. The same identity bounds the cost by
$\sup_{z>0}\log((1+z)/B_c(z))$.

To prove $B_c(z)\ge 7(1+z)/9$, it is enough to take $z\le1$.
After dividing by $1+z$, the second expression is invariant under
inversion and the first is increasing. For $z\le 2/7$ use
$B_c(z)\ge1$. Otherwise put
$P=7(1+z)/9$ and $R=P-z=(7-2z)/9$.
If the first expression is below $P$, then $2^{-c}<R$.
Use the indicated integers for each interval.
\[
\begin{array}{c|c|c}
 z &(d,a,w)& z(1+z)(7-2z)(\ln g)'\\ \hline
 {}[2/7,11/25] &(22,4,15)&-28+104z-66z^2\\
 {}[11/25,1/2] &(53,11,39)&-77+238z-162z^2\\
 {}[1/2,1] &(29,7,23)&-49+122z-90z^2
\end{array}
\]
Here $g=P^d R^w/z^a$. For each row the integer inequality
$2^w a^a(d-a)^{d-a}<d^d$ gives $H(a/d)>w/d$. Thus
\[
 (1+z^{1/c})^c\ge 2^{cH(a/d)}z^{a/d}
     >(z^a/R^w)^{1/d}.
\]
It remains to check $g\le1$. The first two derivative numerators
are concave quadratics negative at zero and positive at the right
endpoint. Hence neither permits an interior maximum. The last
has negative discriminant and negative leading coefficient.
At a tested endpoint $z=r/s$ the required integer inequality is
\[
 {}[7(s+r)]^d(7s-2r)^w s^a < (9s)^{d+w} r^a .
\]
Direct substitution of both endpoints in each row verifies it.
\end{proof}

Round the numbers of positive and negative left positions down
separately. This preserves feasibility and costs $O(\log(n+1))$
in the unnormalized entropy expressions, by writing each as
a sum of terms $t\log t$ and using $0\log 0=0$.
Summing the cover over at most $n$ layers now gives
\[
 \sum_i w_i \le (9/7)^n\,2^{O(n^{5/6}+n^{2/3}\log(n+1))},
\]
which proves the theorem.

\section{Conclusion and Open Questions}
A common syndrome lets one hidden bit protect an entire visible
product of rows and columns. The resulting construction reduces
the exponent for sharing a single bit under arbitrary monotone
policies. Can one obtain subexponential total length? Can a
comparable exponent be achieved if the dealer must use a bounded
number of independent fair bits?

\appendix
\section{Formal verification}
The file \texttt{OneBitSharing.lean} imports Mathlib and uses
namespace \texttt{BitShare}. \texttt{Input.matching},
\texttt{Input.diagonal}, \texttt{Input.round} and
\texttt{Input.seed} cover the modular tests, rounding and the
interpolation maps in the more general setting of \cite{V1}.
\texttt{Tilt.centered} and \texttt{Tilt.conditional} prove the
fixed-matrix change of measure for a bounded centered perturbation
and jointly surjective evaluations on the required sets. Here we
use that argument with just a fair bit as the target law.

Theorem \texttt{BitShare.Rate.binary\_policy} proves the
$0.464$ bound. For the improved rate, \texttt{Syndrome.binary\_policy} proves
Theorem~\ref{thm:main} with its full quantifiers, including the
total fixed binary length and an independent finite seed. The
proof uses a different order of blocking and covering.

The file \texttt{Syndrome.lean} imports \texttt{OneBitSharing}.
In \texttt{Syndrome}, \texttt{lift\_zero} extends a zero sum along
commuting retractions. \texttt{uniform\_image} and \texttt{restrict\_uniform}
prove the uniform image and affine restriction laws given
surjectivity on the kernels. \texttt{failed\_and} proves independence
of any proper subset of an additive split.

For the source, \texttt{tilted} uses \texttt{BitShare.Tilt.conditional}
with the diagonal, cross and weighted balance conditions.
\texttt{authorized} proves reconstruction using disjointness of the
chosen supports. Given injectivity and solvability on admissible
supports, \texttt{common} identifies one missing set. \texttt{forbidden}
then proves equality against every test of the joint array of
visible measurements and accessible headers. \texttt{Source.sufficient}
and \texttt{Source.joint} factor the entire array through one masked
bit, one observation and the remaining independent tapes.

\texttt{full\_rank} bounds the probability of a nonempty zero column
sum for a uniform binary matrix. \texttt{covering} gives a simultaneous
cover if the sum of the failure bounds is below one.
\texttt{Price.continuous\_prices} proves the three interval bounds
by differentiation. \texttt{Price.support} handles all real slopes.
\texttt{Price.optimal\_split} uses Mathlib's compact convex separation
and concavity of binary entropy to bound both charges in natural
units by $\ln(9/7)$. \texttt{Price.exponent} proves the stated
strict decimal inequality in bits.

\pa{From measurements to shares}
\texttt{Local.eval} expresses a modular test coordinate as a table
depending on at most $d$ blocks. The proof permits repetitions in
an ordered list of $d$ indices. \texttt{low\_header} adds the terms
over the binary field. \texttt{field\_data} instantiates the source
over a field of size $3^{5+l}$, with the fair bit law obtained by
\texttt{Input.round}. It uses fixed-weight words on all padded
positions. \texttt{Grid.slot\_ok} proves the access rule for a table
entry. \texttt{Layout.shift} extends the difference of two local
representations to an element of the kernel. \texttt{Layout.hide}
uses translation by this element to prove equality of the laws
of actual shares, including partial information from failed gates.
\texttt{Source.realize} combines these gates and charges their
binary encodings. It allows a common padded alphabet for the two
kinds of tables.

\pa{Fixed blocks}
Fix a sufficiently large block size $b$ depending on the desired
slack. For each layer within one block, \texttt{MatrixCover.layer}
uses \texttt{BitShare.Rate.partition\_cover} for the splits.
On a left side of size $\ell$, a matrix with $\ell-s+1$ rows
fails at a fixed $s$-set with probability at most $1/2$.
\texttt{MatrixCover.enough} uses $\ell+1$ matrices to cover all
such sets. Each resulting piece has weight equal to its number of
syndromes plus its number of columns. \texttt{Cost.prices} rounds
the two left counts down, using uniform continuity of $-x\ln x$
at the endpoints as well as in the interior. For each $\eta>0$,
\texttt{Cost.packs} bounds the sum of weights by
$\exp((\ln(9/7)+9\eta)b)$ for all sufficiently large $b$.

Take the product of these covers over $a=k^4$ blocks and pad the
last positions. The sum of the products of syndrome counts and
the sum of the products of column counts are each bounded by the
$a$th power of the one-block weight sum. In \texttt{Tile.secure},
a header omits a label if it occurs on a positive row of that
column. The common missing label still survives on every visible
column for a forbidden coalition. \texttt{finite\_scheme} counts
the resulting shares and pads each player separately.
\texttt{Cost.Slim.budget} bounds the remaining factor by
$\exp(O_b(k^3))$. \texttt{Cost.pad} handles the space between
consecutive fourth powers. These steps prove the exponent in
\texttt{Cost.end\_to\_end} without requiring the particular
finite estimate~\eqref{eq:draw}.

\href{https://github.com/guyz/papers/tree/mpc-v4/2026/mpc/one-bit-sharing}{Lean sources and verification guide}.


\begin{thebibliography}{ABFNP}
\bibitem[AA]{AA} B. Applebaum and B. Arkis.
\href{https://eprint.iacr.org/2018/001}{On the power of amortization
in secret sharing: $d$-uniform secret sharing and CDS with constant
information rate}. TCC, 2018.
\bibitem[ABFNP]{ABFNP} B. Applebaum, A. Beimel, O. Farr\`as,
O. Nir and N. Peter. \href{https://eprint.iacr.org/2019/231}{Secret-sharing
schemes for general and uniform access structures}. EUROCRYPT, 2019.
\bibitem[AN]{AN} B. Applebaum and O. Nir.
\href{https://eprint.iacr.org/2021/470}{Upslices, downslices, and
secret-sharing with complexity of $1.5^n$}. CRYPTO, 2021.
\bibitem[BN]{BN} A. Beimel and O. Nir.
\href{https://eccc.weizmann.ac.il/report/2026/213/}{The power of
multislices in monotone computation}. ECCC TR26-213, 2026.
\bibitem[Gro]{Grolmusz} V. Grolmusz.
\href{https://www.cs.utexas.edu/~danama/courses/codes/grolmusz.pdf}{Superpolynomial
size set-systems with restricted intersections mod 6 and explicit
Ramsey graphs}. Combinatorica 20, 71--86, 2000.
\bibitem[Nir]{Nir} O. Nir.
\href{https://eccc.weizmann.ac.il/report/2026/146/}{Resolving the
worst-case complexity of linear secret sharing}. ECCC TR26-146,
revision 1, 2026.
\bibitem[Z]{V1} G. Zyskind.
\href{https://github.com/guyz/papers/tree/mpc-v1/2026/mpc/one-bit-sharing}{Perfect
one-bit secret sharing with exponent 0.464}. First version, 2026.
\end{thebibliography}
\end{document}